\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribed color classes in K4-free edge-Ramsey graphs for triangles},pdfauthor={Claudio Mattioni}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{K_2\sqcup K_1}
\newcommand{\oct}{K_{2,2,2}}
\newcommand{\cT}{\mathcal T}
\newcommand{\twoT}{K_3\sqcup K_3}
\title{\vspace{-1.8em}\bfseries Prescribed color classes in $K_4$-free\\[2pt]
edge-Ramsey graphs for triangles}
\author{Claudio Mattioni}
\date{Version 2.0 \quad 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\F$ consist of the $K_4$-free graphs in which every red--blue edge coloring contains a monochromatic triangle. We characterize the graphs $H$ that can remain after removing four independent sets from a member of $\F$. A $K_4$-free $H$ occurs exactly when it contains an induced copy of $\A$ or of the octahedral graph $\oct$. Consequently, two specified color classes in a proper six-coloring can induce any bipartite graph having both an edge and a missing edge across its given parts. At least six vertex deletions are needed to obtain a three-colorable graph. If six suffice, the graph has at least $150$ vertices and $1{,}652$ edges. The proofs combine an explicit coloring, a partite Ramsey construction and finite certificates with a solver-free checker.
\end{abstract}

\section{The deletion problem}

All graphs are finite, simple and undirected. Write $G\to(3,3)$ if every red--blue coloring of $E(G)$ contains a monochromatic triangle. Call a coloring without such a triangle \emph{admissible}. Put
\[
  \F=\{G:K_4\not\subseteq G,\ G\to(3,3)\},
  \qquad
  \tau_k(G)=\min\{|S|:\chi(G-S)\le k\}.
\]
Thus $|V(G)|-\tau_k(G)$ is the largest order of an induced $k$-colorable subgraph. We allow empty color classes. Given a fixed $K_4$-free graph $H$, we ask whether some $G\in\F$ has a set $S$ with $G[S]\cong H$ and $\chi(G-S)\le k$. We call $H$ the \emph{core} of this partition. All occurrences of a prescribed core are induced.

\begin{theorem}[Four classes, computer-assisted]\label{th:four}
A $K_4$-free graph $H$ occurs as a core with four outside color classes if and only if $H$ contains an induced copy of $\A$ or $\oct$.
\end{theorem}

\begin{theorem}[Three classes, computer-assisted]\label{th:three}
For every $G\in\F$ one has $\tau_3(G)\ge6$. If $|S|=6$ and $G-S$ is three-colorable, then $G[S]\cong\twoT$ and every color class in every proper three-coloring of $G-S$ has at least $39$ vertices. The same hypothesis implies
\[
   |V(G)|\ge150\qquad\text{and}\qquad |E(G)|\ge1{,}652 .
\]
\end{theorem}

\section{Background and strategy}

The minimum order of a graph in $\F$ is the edge Folkman number $F_e(3,3;4)$, finite by Folkman's theorem~\cite{Folkman}. Every $G\in\F$ has $\chi(G)\ge6$. Indeed, the edges and nonedges of a five-cycle give an admissible coloring of $K_5$. Pulling it back through a proper five-coloring of $G$ would color every triangle admissibly. Existence of members of $\F$ with chromatic number six follows from the construction of Ne\v{s}et\v{r}il and R\"odl~\cite{NR}, as noted in~\cite[p.~3]{XLR}.

Our question specifies the subgraph induced by vertices outside a bounded number of independent sets. The cases $k=1,2$ concern the independence number and the largest induced bipartite subgraph, respectively. See Bikov and Nenov~\cite{BN} for the independence number and~\cite{M} for related deletion bounds. The proofs below are independent of those computations.

For four outside classes, the obstruction-free cores have a simple form. Section~\ref{sec:direct} gives a coloring for all of them. To show that the two remaining patterns actually occur, we give a finite criterion for arbitrary $k$. Its converse requires a Ramsey construction because several locally permitted triangles can together create a forbidden $K_4$. For three classes we use the same criterion in a different way. A table with just one monochromatic triangle forces every graph in $\F$ with the specified partition to realize that triangle. Sections~\ref{sec:rep} and~\ref{sec:edges} strengthen the bounds of $123$ vertices and $1{,}203$ edges in Proposition~\ref{pr:123} of the \href{https://doi.org/10.5281/zenodo.25684215}{first version}. We force repetitions of types and control which required edges can share endpoints.

\section{An explicit coloring for four outside classes}\label{sec:direct}

\begin{lemma}\label{lem:shape}
If a $K_4$-free graph contains neither of the induced subgraphs in Theorem~\ref{th:four}, it is complete multipartite with at most three parts. If it has three nonempty parts, one has size one.
\end{lemma}
\begin{proof}
Declare two vertices equivalent if they are equal or nonadjacent. Failure of transitivity would give an edge and a third vertex adjacent to neither endpoint. Thus the equivalence classes are the parts of a complete multipartite graph. Four nonempty parts give a $K_4$. Three parts of size at least two give an induced $\oct$.
\end{proof}

\begin{lemma}\label{lem:direct}
Let $G$ be $K_4$-free with a core as in Lemma~\ref{lem:shape} and four independent outside sets $W_0,W_1,W_2,W_3$. Then $G$ has an admissible coloring.
\end{lemma}
\begin{proof}
Write the parts of the core as $X,Y,\{z\}$. If there are at most two nonempty parts, take them as $X,Y$, allowing empty parts, and adjoin a temporary vertex $z$ adjacent precisely to the core. This preserves $K_4$-freeness since the original core is bipartite. We can discard $z$ at the end.

Color $XY$ red and the edges from $z$ to $X\cup Y$ blue. We call an edge from an outside vertex to the core a \emph{ray}. Use the following colors on existing rays.
\[
\begin{array}{c|cc}
     & X&Y\\\hline
 W_0,W_2&\text{red}&\text{blue}\\
 W_1,W_3&\text{blue}&\text{red}
\end{array}
\]
If $u$ sees $z$, then $u$ cannot see both $X$ and $Y$, since $u,z$ and two such neighbors would form a $K_4$. Give $uz$ the opposite color to the rays of $u$ into $X\cup Y$ when there are any, and either color otherwise. Every triangle with at least two core vertices now has both colors.

For outside edges regard $0,1,2,3$ as the vertices of a cycle in this order.

\smallskip\noindent
\emph{Consecutive classes.}
Start with red on $01,23$ and blue on $12,30$. Reverse the color of an edge $uv$ exactly when both $uz$ and $vz$ exist and have its initial color. The endpoints have opposite ray colors at each common neighbor in $X\cup Y$, and the reversal rule protects triangles through $z$.

\smallskip\noindent
\emph{Opposite classes.}
Call an edge between $W_0,W_2$ or between $W_1,W_3$ a diagonal. If exactly one endpoint sees $z$, give the diagonal the color of that endpoint's ray to $z$. At any common core neighbor the ray from this endpoint has the other color. In the remaining cases the common core neighbors of the endpoints lie in at most one part, since they form an independent set. In $X$ or $Y$ the common ray color is constant, and we avoid it. If the sole common neighbor is $z$, avoid the color of the two rays when they agree. With no restriction either color works. This handles every triangle with exactly one core vertex.

An outside triangle has one diagonal and two consecutive-class edges of opposite initial colors. At most one of the latter edges can be reversed, since two reversals would make all three vertices neighbors of $z$. If one edge is reversed, exactly its endpoints see $z$. The diagonal therefore takes the initial color of the reversed edge, so those two edges have different final colors. This proves admissibility.
\end{proof}

For example, $\chi(G-(N[u]\cap N[v]))\ge5$ for every edge $uv$ in a graph $G\in\F$. The intersection of the closed neighborhoods induces the edge joined to an independent set, so Lemma~\ref{lem:direct} applies.

\section{A finite criterion for a prescribed core}\label{sec:criterion}

Fix $H$ and $k\ge1$. An outside vertex in class $i$ with neighborhood $S$ in $H$ has \emph{type} $(i,S)$. The full set of types consists of all $0\le i<k$ and all $S\subseteq V(H)$ for which $H[S]$ is triangle-free. For the moment let $\cT$ be any subset of these types. Two types $p=(i,S)$ and $q=(j,T)$ form a permitted pair when
\[
                  i\ne j\qquad\text{and}\qquad H[S\cap T]\ \text{is independent}.
\]
Three types form a permitted triple when all three pairs are permitted and the intersection of their three neighborhoods is empty.

A \emph{table} assigns one of two colors to each core edge, each ray $px$ for $p=(i,S)$ and $x\in S$, and each permitted pair. We test every triangle of these entries that contains a core vertex. For triangles entirely on types we test only permitted triples. A table passes if all tested triangles have both colors.

\begin{theorem}[Finite criterion]\label{th:finite}
A passing table on $\cT$ exists if and only if every $K_4$-free extension of $H$ with a proper $k$-coloring outside $H$ using only types from $\cT$ has an admissible edge coloring. In particular, failure for any restricted set of types suffices to realize $H$ as a core in some graph of $\F$.
\end{theorem}

\begin{proof}
A passing table colors an extension by replacing each outside vertex with its type. A triangle in a neighborhood $S$, an edge in the intersection for two adjacent vertices, or a common core neighbor for an outside triangle would complete a $K_4$. Hence every edge and triangle of the extension is covered by the table.

For the converse we construct one finite extension that enforces uniformity on a smaller subgraph. We give the partite argument in detail. It is a special case of the method used for Ramsey classes with free amalgamation, as in~\cite{EHN}.

Call a graph with vertex labels in $\cT$ \emph{legal} if its edges use only permitted pairs, its triangles use only permitted triples, and it has no $K_4$. In particular, each label class is independent. A legal graph can be attached to $H$ by adding exactly the prescribed rays. The resulting graph is $K_4$-free, by considering the number of core vertices in any proposed four-clique. Also, the first coordinates give a proper coloring of the outside graph.

Start with $D_0$ consisting of a disjoint union of one vertex per type, one edge per permitted pair and one triangle per permitted triple, using fresh vertices for each component. This graph is legal. The following two operations enlarge a finite legal graph $D$. Each guarantees an induced, label-preserving copy of $D$ with one specified uniformity property in any coloring of the larger graph.

\paragraph{One label.}
Let $L$ be the set of vertices of $D$ with label $p=(i,S)$, and put $r=2^{|S|}$. To make the vector of ray colors constant on $L$, take an independent set $U$ of $r(|L|-1)+1$ vertices with label $p$. For every injection $L\to U$, attach a fresh copy of $D-L$ with exactly the original adjacencies to the image of $L$. Add no further edges. In any coloring of $U$ with $r$ colors, some $|L|$ vertices have the same color. The corresponding attached copy completes them to the desired $D$. We skip empty $L$.

\paragraph{One pair of labels.}
For a permitted pair $p,q$, let $F=D[L\cup R]$ be the bipartite graph on their two label classes $L,R$. If $E(F)$ is empty there is nothing to do. Otherwise take $N$ from the Hales--Jewett theorem~\cite{HJ} for two colors and alphabet $E(F)$. On $L^N$ and $R^N$ take the bipartite graph in which two words are adjacent exactly when their entries form an edge of $F$ at every coordinate. An edge of this graph is a word in $E(F)^N$.

A combinatorial line fixes some coordinates to specified letters and uses the same variable letter in all remaining coordinates, of which there is at least one. Each line gives an induced copy of $F$. For a vertex of $L$ use that vertex at every variable coordinate and the left endpoint of the prescribed edge at each fixed coordinate. Do the same on the right. A variable coordinate preserves distinctness and every nonedge, and the fixed coordinates preserve every edge. For each line attach a fresh copy of $D-(L\cup R)$ to this induced copy of $F$, restoring precisely the incidences in $D$. The Hales--Jewett theorem supplies a monochromatic line in any edge coloring of the product. Its attached copy of $D$ has all $p,q$ edges of the same color.

\paragraph{Legality and extraction.}
Both base graphs are legal. In either operation a clique meeting an attached piece lies in that piece together with its own image of the attachment set. The image is induced. Thus the clique already occurs in a copy of $D$, which proves legality. Apply the operations successively for each label and then each permitted pair, obtaining a finite legal graph $D_*$. Attach $D_*$ to one fixed copy of $H$.

By hypothesis this extension has an admissible coloring. Regard the vector of ray colors at each outside vertex as its vertex color. Extract induced copies in the reverse order of the operations. Uniformity already achieved is preserved under restriction. In the final copy of $D_0$ all ray vectors agree within each label and all edges agree within each label pair. Together with the coloring of $H$, these colors define a table. Every test is witnessed by a component of $D_0$ together with core vertices, or by the core itself. The table therefore passes.
\end{proof}

\section{The two minimal cores for four classes}

We encode a table by a Boolean variable for each entry, with truth meaning red. For every tested triangle with entries $x,y,z$ impose the clauses
\[
 (x\lor y\lor z) \qquad\text{and}\qquad
 (\neg x\lor\neg y\lor\neg z).
\]
No symmetry restrictions are imposed. The following two instances use four copies of the indicated neighborhood family, one for each outside color.

\begin{lemma}[Computer-assisted]\label{le:unsat}
Neither of the following restricted tables can pass.
\begin{itemize}
\item For $A=\A$ on vertices $0,1,2$ with edge $01$, use all seven nonempty subsets.
\item For $B=\oct$ with parts $\{0,1\},\{2,3\},\{4,5\}$, use the twelve edges as two-element neighborhoods and also the nonedge $\{0,1\}$.
\end{itemize}
\end{lemma}
\begin{proof}
All the listed sets induce triangle-free graphs. Section~\ref{sec:check} gives the verification of the following two refutations. Each ends with a derivation of the empty clause.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
Core & Types & Variables & Triangles & Clauses & Derived clauses\\
\midrule
$A$ &28&319&902&1,804&14,206\\
$B$ &52&1,058&6,644&13,288&27,032\\
\bottomrule
\end{tabular}
\end{center}
\vspace{-1.4em}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:four}]
Lemmas~\ref{lem:shape} and~\ref{lem:direct} give necessity. For sufficiency, let $J$ be a copy of $A$ or $B$ induced in $H$. Lemma~\ref{le:unsat} and Theorem~\ref{th:finite} give $G_J\in\F$ with core $J$ and four outside classes. Identify that core with the given copy in $H$, with no edges between $H-J$ and $G_J-J$. Every clique lies in one of the two graphs, and the union has the arrowing property because it contains $G_J$. Deleting $H$ leaves the four outside classes.
\end{proof}

\begin{corollary}\label{co:pair}
Let $P,Q$ be the given parts of a bipartite graph $J$. They occur as two entire color classes of a proper six-coloring of some $G\in\F$, with $G[P\cup Q]=J$, exactly when $0<e(J)<|P||Q|$.
\end{corollary}
\begin{proof}
A bipartite $J$ cannot contain $B$. If it contains an edge and avoids induced $A$, it is complete bipartite by Lemma~\ref{lem:shape}. It is connected, so its bipartition is unique up to exchange. Conversely, an induced $A$ supplies both an edge and a missing cross edge. Apply Theorem~\ref{th:four} and use separate colors for $P,Q$.
\end{proof}

\begin{corollary}\label{co:min}
The minimum of $\tau_4$ on $\F$ is three. Every three-vertex set whose deletion leaves a four-colorable graph induces precisely one edge. There is a subgraph-minimal member of $\F$ with $\chi=6$, $\tau_4=3$ and $\tau_5=1$ simultaneously.
\end{corollary}
\begin{proof}
The first two assertions follow from Theorem~\ref{th:four}. Start with an extension of $A$ and take a subgraph minimal with the arrowing property. It retains all three marked vertices and their edge, since otherwise the remaining core would violate the theorem. Coloring the core with two colors gives $\chi\le6$. Deleting one endpoint of the marked edge leaves a five-colorable graph. The opposite bounds follow from $\chi\ge6$.
\end{proof}

The octahedral case is also essential. Its extension contains a vertex-minimal member of $\F$ retaining the full induced octahedron. Indeed, any proper induced subgraph of $B$ avoids both patterns, so deleting any marked vertex while retaining the arrowing property would contradict Theorem~\ref{th:four}.

\section{Three outside classes}\label{sec:six}

Here we use only the direct implication of Theorem~\ref{th:finite}. We exclude all but one six-vertex graph and then force specific neighborhoods and edges for the remaining graph.

\begin{lemma}[Computer-assisted]\label{le:six}
If $G\in\F$, $|S|=6$ and $\chi(G-S)\le3$, then $G[S]\cong\twoT$.
\end{lemma}
\begin{proof}
A bipartite core would give $\chi(G)\le5$. Among the $2^{15}$ labeled six-vertex graphs, $22{,}449$ are nonbipartite and $K_4$-free. Ten are copies of $\twoT$. The other $22{,}439$ are covered by $84$ isomorphism classes. For each of these the supplement gives a passing table with all three copies of every triangle-free neighborhood, including the empty set. The checker verifies all $5{,}618{,}907$ triangle tests across the $84$ tables and checks coverage by all permutations of the six vertices. Section~\ref{sec:check} describes the enumeration. The direct implication of Theorem~\ref{th:finite} excludes every covered graph.
\end{proof}

\subsection{Forcing a specified triangle}

For a fixed core and partition, a tested triangle is \emph{realized} if actual vertices with its specified types and core labels form a triangle. A table with just one failed test forces that test to be realized in every member of $\F$ with this partition. Indeed, pull back the colors along the type map. Any monochromatic triangle in this edge coloring must map to the failed test. The argument applies separately to every relabeling of the core and the classes.

Label the two core triangles by $L=\{0,4,5\}$ and $R=\{1,2,3\}$. An outside neighborhood meets each triangle in a proper subset, so there are $7^2=49$ possible neighborhoods for each of the three classes.

\begin{lemma}[Computer-assisted]\label{le:twins}
For these two disjoint triangles, each row gives the unique failed test of a separate full table. A fourth table passes when the two types $(0,\{4\})$ and $(0,\{2\})$ are both omitted.
\begin{center}
\begin{tabular}{ccc}
\toprule
Core vertex & First type & Second type\\
\midrule
$2$ & $(1,\{2,4\})$ & $(2,\{2,3,5\})$\\
$2$ & $(1,\{2,4\})$ & $(2,\{1,2,4,5\})$\\
$4$ & $(0,\{0,1,3,4\})$ & $(1,\{2,4\})$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
The four assignments in \texttt{twins.txt} use the same $6{,}732$ entries. Each of the first three is tested on all $66{,}933$ permitted triangles. For the last assignment the checker ignores triangles using either omitted type and tests all $63{,}261$ remaining triangles. The lists of failed tests are exactly the three specified singletons and the empty list, respectively.
\end{proof}

\begin{proposition}\label{pr:123}
Suppose $G\in\F$ has the two-triangle core and three outside classes. In each class every triangle-free neighborhood meeting both $L$ and $R$ occurs. In addition, for one of $L,R$ all three singleton neighborhoods on that triangle occur in the class. Consequently $|V(G)|\ge123$ and $e(G)\ge1{,}203$.
\end{proposition}

\begin{proof}
Permute the three classes and apply arbitrary permutations within the triangles, also allowing interchange of the triangles. Row one of Lemma~\ref{le:twins} forces, in each class, all neighborhoods of sizes $(1,1)$, $(1,2)$ and $(2,1)$ on $(L,R)$. Row two also forces all those of sizes $(2,2)$. These give $9+18+9=36$ distinct types per class.

By the fourth table, a class cannot simultaneously lack a singleton neighborhood from $L$ and one from $R$. Otherwise relabeling takes the two missing types to the two omissions in that table, giving an admissible coloring of $G$. Thus each class supplies at least three more types. The choice of triangle may depend on the class. We obtain
\[
                        |V(G)|\ge 6+3(36+3)=123 .
\]

For the edge count, fix an ordered pair of distinct classes. Choose a type in the first class with neighborhood $X$ of sizes $(1,1)$, in nine ways. We count forced neighbors in the second class by their distinct neighborhoods $Y$.
\begin{itemize}
\item Row one forces eight choices. Choose which triangle contributes two vertices to $Y$. On that triangle use the point of $X$ and one of the two others. On the other triangle use one of the two points outside $X$.
\item Row two forces four choices with sizes $(2,2)$ containing $X$, by adding a point on each triangle.
\item Row three forces four more with sizes $(2,2)$ meeting $X$ in exactly one point. Choose the triangle of that point and its companion there. The other triangle contributes both points outside $X$.
\end{itemize}
Each choice is a relabeling of the indicated row, with the smaller type put in the first class. It requires an actual edge. Its endpoint of sizes $(1,1)$ determines the orientation, so we count distinct edges across the six ordered pairs. There are at least $6\cdot9\cdot16=864$ outside edges. Each class contributes at least $9\cdot2+18\cdot3+9\cdot4+3=111$ rays. Adding the six core edges yields the asserted bound.
\end{proof}

One consequence will be useful before counting edges. Fewer than six deletions cannot suffice. Otherwise, add isolated vertices to the graph and include them in the deleted set to bring its size to six. The graph still belongs to $\F$, contrary to Lemma~\ref{le:six} since the new core has an isolated vertex.

\section{Repetitions among the outside types}\label{sec:rep}

For the rest of the proof we use the labels of the six assignments $T_1,\ldots,T_6$ in \texttt{tables.txt}. Send the old vertices $(0,1,2,3,4,5)$ to $(0,3,4,5,1,2)$, respectively. Thus $L=\{0,1,2\}$ and $R=\{3,4,5\}$. Encode a neighborhood $U$ by its decimal mask $\sum_{u\in U}2^u$. We use a mask also to denote its set. Partition the neighborhoods meeting both triangles into families
\[
  Z\ (1,1),\qquad X\ (1,2)\text{ or }(2,1),\qquad Y\ (2,2),
\]
of sizes $9,18,9$. A type consists of a class and a mask. Its multiplicity is the number of vertices of that type. Call the type \emph{repeated} if its multiplicity is at least two. The vertices of a repeated type may have different outside neighbors.

The first four assignments give Lemma~\ref{le:twins} in the new labels. The failed tests of $T_1,T_2,T_3$ involve the mask pairs $(18,52),(18,30),(18,43)$ with the $Z$ endpoint first. Write $F$ for the $864$ pairs of types obtained under relabeling, as counted in Proposition~\ref{pr:123}. Each pair in $F$ requires an edge. In $T_4$ the two omissions are $(0,2)$ and $(0,16)$.

\subsection{Two constraints from failed tests}

Fix an ordering $A,C,B$ of the outside classes, corresponding to $0,1,2$. Mark a cell $z$ of the $3\times3$ grid $Z=L\times R$ when $(C,z)$ has multiplicity one. Suppose that the pairs joining $(C,z)$ to $(A,x)$ and $(B,y)$ both lie in $F$, and that $z\cap x\cap y\ne\varnothing$. If $z$ is marked and an edge joins the latter two types, then at least one of them is repeated. Otherwise these two vertices, the unique vertex at $(C,z)$ and a common core neighbor form a $K_4$.

\paragraph{The fifth assignment.}
The only two failures of $T_5$ use core vertex $3$ and masks $(11,30)$ or $(42,30)$ in $A,B$. At least one of these two outside pairs must occur as an edge, since otherwise the table would color $G$ admissibly. For the first pair the obstruction above applies with either $18$ or $34$ as the marked cell. For the second it applies with either $9$ or $12$.

Call a cell \emph{defective} if its row contains a marked cell other than itself and its column also contains a marked cell other than itself. The cell need not be marked. For the cell $10=\{1,3\}$ the other row cells are $18,34$ and the other column cells are $9,12$. Thus if $10$ is defective we need a repetition among $(A,11),(A,42),(B,30)$.

Relabeling gives the following rule. For each defective $z$ and each $y\in Y$ containing $z$, at least one of
\[
 (B,y),\quad (A,z\cup(L\setminus y)),\quad (A,z\cup(R\setminus y))
\]
is repeated. Indeed the permutations of the two triangles act transitively on these inclusions. With $d$ defective cells we have $4d$ requirements. Each $Y$ mask contains four cells. Each $X$ mask can appear for two choices of $z$, with two choices each for the extra point of $y$ on the side where that mask has size one. This gives at least $d$ repeated types in $X$ of $A$ and $Y$ of $B$ together. Reversing $A,B$ gives at least $d$ more in disjoint families.

\paragraph{The sixth assignment.}
The nine failed tests of $T_6$ all contain a pair in $A,B$ from the following list.
\[
      (19,14),\quad(19,30),\quad(19,46),\quad(43,49),\quad(43,53).
\]
In each case the obstruction applies with $z=34$. Thus when $34$ is marked we need a repetition among the seven class-specific types in the list. We use this requirement for both orders of $A,B$ under all $72$ core automorphisms.

\begin{proposition}[Computer-assisted]\label{pr:150}
At least $27$ types with masks in $Z\cup X\cup Y$ are repeated. Consequently $|V(G)|\ge150$ and $e(G)\ge1{,}473$ under the hypotheses of Proposition~\ref{pr:123}.
\end{proposition}
\begin{proof}
Suppose $k$ cells are marked for $C$. We claim that at least $2k$ types with masks in $X\cup Y$ are repeated in the other two classes together. The fifth assignment proves this if $d\ge k$. Of the $512$ grids, the counts with $d<k$ are $9,18,42,36$ for $k=1,2,3,4$ respectively, with none for other $k$.

For each remaining grid the checker forms the family of sets required to contain a repetition by the two rules. Can we hit them all with a budget of $2k-1$ types? Pick one unmet set, branch over each member, discard all sets containing that member and decrease the budget by one. The empty family succeeds. A nonempty family with zero budget fails. This explores every possible way of meeting the requirements up to the budget, since any solution must hit the chosen set. All $105$ searches fail, with $256{,}104$ nodes in total.

Sum the claim over $C$. Each repetition in $X\cup Y$ is counted twice, so there are at least as many such repeated types as marked cells across the three grids. Each unmarked cell is already a repeated $Z$ type by Proposition~\ref{pr:123}. This proves the claim of $27$ repetitions and gives $123+27=150$ vertices.

Each added vertex supplies at least two rays. Also, for each ordering $A,C,B$, assignment $T_5$ requires an edge for every $(z,y)$ with $z\in Z$, $y\in Y$, $z\subset y$, regardless of the markings. Its two alternatives join the displayed $X$ types in $A$ to $(B,y)$. An edge recovers its orientation from its mask sizes and recovers $z$ from the mask intersection. Hence the $6\cdot36=216$ groups of alternatives are pairwise disjoint, and their union $D$ of $432$ pairs misses $F$. This gives $1{,}203+54+216=1{,}473$ edges.
\end{proof}

\section{Counting additional edges}\label{sec:edges}

We may pass to an induced subgraph minimal with the arrowing property. It retains all six core vertices since fewer deletions cannot suffice. Restrict the outside coloring and apply all previous bounds to this subgraph, which we again call $G$. Choose one actual edge in each of the $216$ groups in $D$.

\subsection{Forcing several neighbors at one vertex}

Some vertex of type $(1,18)$ has neighbors of all three types
\[
                   (0,43),\qquad(2,30),\qquad(2,52).
\]
To see this, use $T_2$ off the center type $(1,18)$. Its only failure involves that type. After omitting any one of the three indicated neighbors, the checker finds a coloring of the $99$ remaining possible incident edges at the center. For the three omissions it verifies respectively $1{,}580$, $1{,}587$ and $1{,}576$ tests. Specifically, for a link edge $ab$ of color $t$, assigning color $t$ to the spoke to $a$ forces the other color on the spoke to $b$. The program propagates these implications and checks the resulting assignments directly. If every actual center missed a type, we could choose the corresponding assignment separately at each center. No triangle involves two centers, since they are independent. This would color $G$ admissibly.

Relabeling gives $16$ such triples for each of the $27$ center types with mask in $Z$. Join two triples for a fixed center type when they share a label. Direct enumeration gives two disjoint eight-cycles. Each triple contains one $X$ label occurring once and two $Y$ labels, each shared by adjacent triples. Their $32$ distinct labels account for exactly the pairs of $F$ incident to the center type.

Choose a witnessing center vertex for each triple. Mark each cycle edge where the two choices differ, with $h$ marks in all. Each mark requires an extra edge beyond the one counted in $F$, since both centers must meet the shared $Y$ label. The extra edges are distinct because that label is shared at only one adjacency for that center type.

For the $X$ label of a triple, exactly one $Y$ label on its cycle forms a pair in $D$ with it and shares a core neighbor with both the $X$ label and the center. The checker finds every pair of $D$ exactly once. Here is the full pattern, with two digits denoting the positions containing the associated $Y$ label.
\[
\begin{array}{c|cccccccc}
\text{position of }X &0&1&2&3&4&5&6&7\\ \hline
\text{positions of }Y &23&67&45&01&67&23&01&45
\end{array}
\]
If that pair was chosen and neither endpoint type is repeated, the center at the $X$ position differs from the centers at both $Y$ positions. Equality would create a $K_4$ with the common core neighbor. Delete the marked adjacencies. Within each remaining component all choices agree. On a cycle with $s$ marks at most $2s$ positions are separated from both associated positions, as verified for all $256$ sets of marks in the displayed pattern.

Let $b,c$ be the numbers of repeated $X,Y$ types respectively. Each $X$ type occurs in eight alternatives, and each $Y$ type occurs in eight groups, each with a common $Y$ endpoint. Hence $216\le8b+8c+2h$. The $54$ extra rays of Proposition~\ref{pr:150} count only two rays for the second vertex of each of $27$ repeated types. Counting two per repeated type first, we can still add one for each repeated $X$ and two for each repeated $Y$. Together with the additional edges at the centers the gain is
\[
                       b+2c+h\ge27+c+3h/4\ge27.
\]

\subsection{Weights from two changes of color}

In $T_1$ and separately in $T_3$, reverse the outside edge of the unique failure. All new failures are outside triangles. Designate one edge in each as follows, writing $i[m]$ for the type $(i,m)$.
\begin{center}\small
\begin{tabular}{cl}
\toprule
Changed assignment & Designated pairs\\
\midrule
$T_1$ & $0[2]\,2[52]$, $0[11]\,2[52]$, $0[34]\,1[18]$, $0[43]\,2[52]$\\
$T_3$ & $1[18]\,2[9]$, $0[43]\,2[24]$, $0[43]\,2[25]$, $0[43]\,2[28]$, $0[43]\,2[29]$\\
\bottomrule
\end{tabular}
\end{center}
For each of the $432$ relabelings of each changed assignment choose one realized designated edge. Give it weight $1/8$ for the first assignment and $2/8$ for the second. To bound the load on any edge, count all designations at its pair of types, allowing repetitions. The checker gives these upper bounds, indexed by the two mask sizes and their intersection size.
\[
\begin{array}{c|rrrrrrrr}
\text{sizes} &(1,3)&(2,2)&(2,2)&(2,4)&(3,3)&(3,4)&(3,4)&(4,4)\\
\text{intersection}&0&0&1&1&0&1&2&2\\ \hline
\text{eighths}&2&8&4&4&8&6&2&8
\end{array}
\]
No designation lies in $F$. Pairs of $D$ receive at most two eighths, so give each of the $216$ chosen edges in $D$ another six eighths. The total is at least $432(1/8+2/8)+216(6/8)=324$, replacing the earlier $216$ and gaining $108$. Every weighted edge meeting a singleton mask has disjoint masks and weight at most $1/2$. None joins two singleton masks.

\subsection{The cost of singleton masks}

Choose three vertices in each class with distinct singleton masks, as supplied by Proposition~\ref{pr:123}. For each chosen $u$ let $p$ be its sole core neighbor. Fix an admissible coloring of $G-u$ by minimality. Split the outside neighbors of $u$ into their two possible classes and color the edges from $u$ to these classes oppositely. No monochromatic triangle through $u$ can avoid $p$. For either assignment of the colors to classes, both colors of $up$ must fail. Thus in each class at least two neighbors of $u$ see $p$, one with each color on their edge to $p$.

At least three other neighbors of $u$ miss $p$. Indeed, for either color $t$, give $up$ and the spokes to those missing $p$ color $t$, and the remaining spokes the opposite color. The neighbors seeing $p$ are independent by $K_4$-freeness. Failure requires an edge of color $t$ among those missing $p$. Both colors must occur there, requiring at least three vertices.

There are at least $36$ incidences at chosen vertices with outside neighbors seeing their respective $p$. Double counts occur only between chosen vertices with the same $p$. At most three chosen vertices share any $p$, with at most two edges among three by $K_4$-freeness. Groups of size one or two also have at most two thirds as many edges as vertices. Thus at most six double counts occur. Give full weight to these at least $30$ distinct edges, all previously unweighted.

Give weight $1/2$ to each of the at least $27$ incidences with outside neighbors missing $p$. An edge counted twice here joins two chosen vertices with different singleton masks and has zero previous weight. An edge counted once has at most $1/2$ previous weight. This gives a further $30+27/2$ in total without any weight exceeding one.

\begin{proof}[Proof of Theorem~\ref{th:three}]
Lemma~\ref{le:six} and the isolated-vertex argument exclude smaller cores. Proposition~\ref{pr:123} gives the class sizes and Proposition~\ref{pr:150} the order bound. Adding the three gains to the latter proposition's edge count gives
\[
                     e(G)\ge\left\lceil1{,}473+27+108+30+27/2\right\rceil=1{,}652 .
\]
The bounds carry over from the minimal induced subgraph to the original graph.
\end{proof}

\section{Checking the finite certificates}\label{sec:check}

The companion archive contains \texttt{artifact/verify.py} and the four data files it reads. From the extracted root run
\begin{verbatim}
python3 -IB artifact/verify.py
\end{verbatim}
A second program, \texttt{artifact/audit.py}, independently checks both refutations, the colorings, the census and the $864$ forced edge types using bit sets. Both programs need only the Python standard library. The second command is
\begin{verbatim}
python3 -IB artifact/audit.py
\end{verbatim}

\paragraph{Entry order.}
Number the core vertices from zero. Encode $S$ by $\sum_{x\in S}2^x$. Place core vertices first, then types in increasing order of class, breaking ties by neighborhood code. Order table entries lexicographically by increasing endpoint pair. Number them from one. Enumerate triangles by increasing triples of vertices in lexicographic order, with exactly the tests of Section~\ref{sec:criterion}. A hexadecimal assignment uses bit $j-1$ of its integer for entry $j$, with zero blue and one red.

\paragraph{Four classes.}
Generate the positive clause of each triangle followed by the negative clause. Number clauses from one. The files \texttt{A.rup.gz} and \texttt{B.rup.gz} give reverse unit propagation proofs with explicit reasons. Each line contains a new clause, a zero, earlier clause numbers and a second zero. Assume the negation of the new clause. Each listed reason except the last must have one unassigned literal and all others false. Assign that literal true. Every literal of the last reason must be false. Thus the new clause follows from earlier clauses. Append it under the next number. The checker requires a final empty clause. It verifies $329{,}832$ reasons for $A$ and $852{,}966$ for $B$.

\paragraph{Three classes.}
For each of the $2^{15}$ graphs, index the edge bits by the lexicographic pairs of six vertices, starting with the low bit. Reject a graph containing a complete four-set or lying in a bipartite cut, testing all $15$ four-sets and $32$ cuts up to side exchange. Remove exactly the orbit of $\twoT$. Each record of \texttt{six.txt} gives a graph code and assignment in hexadecimal. The checker tests the assignment, removes all images of its graph under the $720$ permutations, and requires exact coverage with no overlapping orbits. For \texttt{twins.txt} it checks the actual labels of all failures, as in Lemma~\ref{le:twins}.

\paragraph{The revised bounds.}
The next two commands use Python 3.10 or later, with assertions enabled.
\begin{verbatim}
python3 -IB artifact/repeats.py
python3 -IB artifact/edges.py
\end{verbatim}
The first program checks the census again, reconstructs the six assignments in \texttt{tables.txt} in the labels of Section~\ref{sec:rep}, and checks the repetition argument. The second reconstructs the forced pairs, extends the three stars and checks the cycles, designated pairs and weights of Section~\ref{sec:edges}. The supplement includes a check of the change of labels and tests with deliberately corrupted inputs.

\paragraph{Search and verification.}
We obtained the refutations with Glucose through PySAT and converted the proof traces to the explicit reason lists above. For the six-vertex graphs we used Boolean satisfiability searches. A local search that flips edges of monochromatic triangles supplied the three tables with exactly one failure. The fourth table came from a satisfiability search after omitting two types. To obtain $T_5,T_6$ we used a Boolean solver starting from near-solutions, restricting the allowed failures to triangles through specified edges and relaxing fixed bits when necessary. The finite proofs require only the supplied results of these searches. In particular, a failed search for a full table would provide no proof of nonexistence.

\paragraph{Independent calculation.}
The second checker encodes positive and negative literals by separate bit sets. For assignments it builds the two monochromatic graphs and intersects neighborhoods to find monochromatic triangles. It also checks bipartiteness by graph traversal and generates the three orbits of required edge types by the $72$ automorphisms of the core and the six permutations of the outside classes. Their respective sizes are $432,216,216$ with disjoint images.

\section{Consequences and an open finite problem}

The two theorems impose different restrictions on proper six-colorings. Corollary~\ref{co:pair} allows a pair of classes with just one edge and arbitrarily many missing cross edges. For order below $150$ or size below $1{,}652$ edges, any three classes together must contain at least seven vertices, since the other three classes form a three-colorable graph. For example, if the two smallest classes have sizes one and two, each of the other four has size at least four.

Theorem~\ref{th:three} leaves one concrete question for the unrestricted minimum of $\tau_3$.
\begin{center}
\emph{Does the full table for two disjoint triangles and three outside classes pass for some assignment?}
\end{center}
An affirmative answer gives $\tau_3(G)\ge7$ for every $G\in\F$. A refutation gives a graph with $\tau_3=6$ by Theorem~\ref{th:finite}. The supplement can generate this precise question as a formula with $6{,}732$ variables and $133{,}866$ clauses. No assumption on symmetry or on the order of the resulting graph is needed.

The construction in Theorem~\ref{th:finite} gives no useful small numerical upper bound. These results restrict candidates for $F_e(3,3;4)$ of order below $100$ without excluding all such candidates. The computations are reproducible finite checks, with no formal proof assistant involved.

\paragraph{Use of AI tools.}
The author initiated and directed this project. OpenAI ChatGPT and Codex developed the mathematical arguments, designed the searches, wrote and tested programs, produced the certificates and drafted the text. No independent human verification of the new arguments is claimed.

\newpage
\section*{Guide to the revision}
The first version is identified by \href{https://doi.org/10.5281/zenodo.25684215}{doi:10.5281/zenodo.25684215}. The numbering through Proposition~\ref{pr:123} has been retained. Theorem~\ref{th:three} now includes the stronger conditional bounds. The table below separates the parts of the argument so that a reader who has checked the first version can focus on the new steps.
\begin{center}\small
\begin{tabular}{@{}llrr@{}}
\toprule
Step & Evidence & Vertices & Edges\\
\midrule
Proposition~\ref{pr:123} & Four original assignments & $123$ & $1{,}203$\\
Proposition~\ref{pr:150} & Two more assignments and repetitions & $150$ & $1{,}473$\\
Section~\ref{sec:edges}.1 & Simultaneous neighbors & $150$ & $1{,}500$\\
Section~\ref{sec:edges}.2 & Reweighted outside edges & $150$ & $1{,}608$\\
Section~\ref{sec:edges}.3 & Singleton neighborhoods and rounding & $150$ & $1{,}652$\\
\bottomrule
\end{tabular}
\end{center}
For the added computations use the supplement to this revision. The earlier deposit contains neither the two additional assignments nor the programs for the last four rows. Checking assignments and enumerations does not by itself establish the counting arguments.

\end{document}